\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage{microtype}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  unicode=true
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Pf}{\operatorname{Pf}}
\newcommand{\MD}{\operatorname{MD}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\RePart}{\operatorname{Re}}
\newcommand{\ImPart}{\operatorname{Im}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\HS}{\mathrm{HS}}

\title{Cycle Traces and Hyperbolicity on Products of Curves,\\
with Applications to Synthetic Arithmetic Riemann--Roch}
\author{Jouni Helminen}
\date{December 28, 2026}

\begin{document}
\maketitle

\begin{abstract}
In \emph{Synthetic Arithmetic Cohomology~I: Construction and Riemann--Roch} (OpenAI, December~25, 2026, Theorem~13.17 and \S 13.9), the synthetic Euler characteristic $\chi(D)$ on $n$ arithmetic axes is shown to equal the matching polynomial $m(\Gamma_D) = \det M_D$ (up to the frame scale $\lambda$, with $\lambda = 1$ in the constructed theory of Theorem~2.8) whenever the seam graph $\Gamma_D$ is a forest, while \S 13.9 explicitly leaves the cycle defect $\delta_{\mathrm{SAC}} = \chi(D) - m(\Gamma_D)$ undetermined even on a triangle $K_3$ with equal edge energies $E > 0$ and zero widths. We establish two sets of results: a characteristic-independent geometric hyperbolicity theorem on products of curves $C^n$, and unconditional structural constraints directly inside the synthetic framework of \cite{openai2026sac1}.

On the geometric side, for any smooth projective curve $C$ of genus $g \ge 1$ over an arbitrary algebraically closed field $k$ and arbitrary pairwise correspondences $\{\Gamma_{ij}\}$, we express the all-graph Hirzebruch--Riemann--Roch polynomial $\chi(C^n, \mathcal{O}(D))$ as a signed $S_n$ cycle-trace sum with unambiguous asymmetric fiber widths $b_{i|ij}$, and prove a \textbf{characteristic-independent Rosati Pfaffian identity}
\[
  \chi\!\left(C^n, \mathcal{O}(D)\right)
  = \left.\left(\prod_{i=1}^n \frac{\partial_{z_i}^{g-1}}{(g-1)!}\right)
    \frac{\Pf\!\bigl(\mathcal{J} L(z)\bigr)}{\Pf(\mathcal{J})}\right|_{z_i = w_i / g},
\]
whose geometric origin is intersecting the Riemann--Roch volume polynomial on $\Jac(C)^n$ with the Abel--Jacobi curves $[C] = \Theta^{g-1}/(g-1)!$. Combining this Pfaffian with the positivity of the Rosati involution yields \textbf{multivariate real stability and hyperbolicity of the intersection polynomial on $N^1(C^n)_{\R}$ in every characteristic}, including supersingular curves with quaternionic endomorphism algebras where Hodge splitting fails. We establish the exact positive Euler cone $\Lambda_{++}$, Lorentzian restrictions and Alexandrov--Fenchel inequalities in the sense of Br\"and\'en--Huh, vertex-deletion interlacing, the sharp universal root bound $|t| \le \rho(B)$, and the Godsil--Gutman edge-sign average $\mathbb{E}_{\epsilon_e}[\chi_{\epsilon F}] = m_G$, while connecting the complex block realization directly to the $(k,m)$-characteristic polynomial of Xu--Xu--Zhu (2021).

On the synthetic side, we keep the boundary between the curve/spectral model and \cite{openai2026sac1} explicit: the synthetic evaluation of $\delta_{\mathrm{SAC}}$ remains open. We prove three unconditional results directly relevant to \S 13.9: (i) a \textbf{sharp simple-cycle stability criterion} showing that $m(C_k; w) + \delta$ is real stable if and only if $|\delta| \le 2\prod_{e \in C_k}\sqrt{E_e}$, which implies that real stability alone cannot select $\delta_{\mathrm{SAC}}$; (ii) an \textbf{unconditional inertia allowance bound} $|\delta_{\mathrm{SAC}}| \le a_1 E_{23} + a_2 E_{13}$ from Definition~11.5; and (iii) an \textbf{exact eight-corner modular-lattice reduction} $\delta_{\mathrm{SAC}} = a_1 b_2 c_3 + a_2 b_3 c_1 - L + R$ ($\lambda = 1$) expressing the unknown triangle constant as the balance between a joint section quotient $L$ and the failure of distributivity $R$ of three section subobjects. We formulate the resulting spectral comparison as an explicit conjecture and back the algebraic identities with exact symbolic/numeric tests and a standalone zero-Mathlib Lean~4.37.1 module.
\end{abstract}

\section{Introduction and Precise Scope in Relation to SAC~I}
\label{sec:intro}

In \emph{Synthetic Arithmetic Cohomology~I: Construction and Riemann--Roch} \cite{openai2026sac1}, OpenAI develops a functorial cohomology theory $R\Gamma_{\mathrm{arith}}(Z_I, D)$ on $n = |I|$ arithmetic axes motivated by intersection theory on a product of smooth projective curves $C^n$ (\S 1.3, pp.~4--5). A divisor $D = ((B_i)_{i \in I}, (p_{ij})_{i < j})$ specifies unary pole bounds $B_i$ and pairwise diagonal vanishing profiles $p_{ij}$, with adjusted widths $w_i(D)$ and pairwise spectral energies (Definition~2.6, p.~9)
\begin{equation}
  \label{eq:sac_energy}
  E_{ij} = \frac{1}{2}\sum_{\rho} |P_{ij}(\rho)|^2
  \qquad\text{(or }\frac{1}{2}\sum_{\pi,\gamma} m_{\pi,\gamma}\|P_{ij}(\pi,\gamma)\|_{\HS}^2\text{ for Artin }L\text{-functions)},
\end{equation}
where $P_{ij}(s) = \int_{\R} p_{ij}(t)\,e^{st}\,dt$ and $\rho = \tfrac12 + i\gamma$ ranges over nontrivial critical-line zeros counted with multiplicity (importing critical-line holomorphy from \cite{openai2026artin}).

In a general abstract Riemann--Roch frame of \cite{openai2026sac1}, Theorem~13.17 (pp.~108--110) proves that whenever the seam graph $\Gamma_D$ is a \emph{forest}, the Euler characteristic satisfies
\begin{equation}
  \label{eq:forest_rr}
  \chi(D) = \lambda\, m(\Gamma_D) = \lambda\, \det M_D,
  \qquad (M_D)_{ii} = w_i,\quad (M_D)_{ij} = \sqrt{E_{ij}}\ \ (i \neq j),
\end{equation}
and for every positive rate vector $h = (h_1, \dots, h_n) \in \R_{>0}^n$, the univariate polynomial $t \mapsto \chi(D + tH)$ has only real roots. In the actual constructed arithmetic theory of Theorem~2.8, the normalization constant is $\lambda = 1$ (established on p.~419 of \cite{openai2026sac1}). Moreover, \cite{openai2026sac1} already evaluates $\chi(D)$ on certain cyclic graphs via zero-width leaf reductions, Hall obstructions, and unique perfect-matching factorizations (Corollary~35.7, p.~268); note also that the ``opposite triangle'' studied in \S\S 22 and 24 (pp.~193--195) is a subobject of a \emph{two-tape} tensor product rather than a three-axis $K_3$ divisor.

On page~111 (\S 13.9), however, \cite{openai2026sac1} isolates a genuine obstruction on a general simple cycle: unary difference recurrences prove that $\chi(D) - \lambda m(\Gamma_D)$ is independent of all unary data, yet do not determine this constant even on a triangle $K_3$ with equal edge energies $E > 0$ and zero widths $w_1 = w_2 = w_3 = 0$, where $m(K_3) = 0$ while $\det M_D = +2E^{3/2}$.

\paragraph{What this paper proves — and what remains open.}
We keep the boundary between classical algebraic geometry, spectral matrix models, and the synthetic counting category of \cite{openai2026sac1} completely sharp:
\begin{itemize}
  \item \textbf{Geometric core (Sections~\ref{sec:hrr}--\ref{sec:spectral_graph}):} On $C^n$ over \emph{any} algebraically closed field $k$, we prove the all-graph $S_n$ cycle-trace Hirzebruch--Riemann--Roch formula with exact asymmetric fiber widths (Theorem~\ref{thm:sn_master}), derive the \textbf{characteristic-independent Rosati Pfaffian realization} (Theorem~\ref{thm:rosati_pfaffian}) via the Abel--Jacobi restriction $[C] = \Theta^{g-1}/(g-1)!$ on $\Jac(C)^n$, and deduce \textbf{hyperbolicity of the intersection polynomial on $N^1(C^n)_{\R}$} in every characteristic, including supersingular quaternionic curves (Corollary~\ref{cor:n1_hyperbolic}). We establish the positive Euler hyperbolicity cone $\Lambda_{++}$, Lorentzian restrictions and Alexandrov--Fenchel inequalities, vertex-deletion interlacing, the sharp universal bound $|t| \le \rho(B)$, and the Godsil--Gutman average $\mathbb{E}_{\epsilon_e}[\chi_{\epsilon F}] = m_G$. For the complex non-Abelian block realization (Section~\ref{sec:blocks}), we explicitly credit the prior-art $(k,m)$-characteristic polynomial of Xu--Xu--Zhu \cite{xuxuzhu2021} and its commuting precursor in Ravichandran--Srivastava \cite{ravichandran2017}, together with the diagonal cycle intersection precedent of Wilms \cite{wilms2019}.
  \item \textbf{Simple-cycle stability and holonomy (Section~\ref{sec:cycle_stability}):} We prove a sharp iff criterion: $p_\delta(w) = m(C_k; w) + \delta$ is real stable if and only if $|\delta| \le 2\prod_{e \in C_k}\sqrt{E_e}$ (Theorem~\ref{thm:cycle_stability_iff}). In particular, $0$, $+2E^{3/2}$, and the spectral trace $\delta_{\mathrm{spec}}$ can \emph{all} satisfy multivariate real stability, so stability alone cannot select $\delta_{\mathrm{SAC}}$. We also exhibit a pure algebraic-geometry hyperelliptic involution counterexample ($\delta_3 = \pm 2g$ at identical bidegrees and energies) and the exact unitary commutator identity $2D - \delta_3 = \|UV - VU\|_F^2$.
  \item \textbf{Unconditional results inside SAC~I (Section~\ref{sec:sac_unconditional}):} Without assuming any spectral continuation, we prove from Definition~11.5 of \cite{openai2026sac1} the inertia allowance bound $|\delta_{\mathrm{SAC}}| \le a_1 E_{23} + a_2 E_{13}$ (Proposition~\ref{prop:allowance_bound}) and reduce $\delta_{\mathrm{SAC}}$ ($\lambda = 1$) via Theorem~11.23 and Lemma~11.16 to the exact eight-corner modular-lattice distributivity defect $\delta_{\mathrm{SAC}} = a_1 b_2 c_3 + a_2 b_3 c_1 - L + R$ (Theorem~\ref{thm:lattice_defect}). Whether $\delta_{\mathrm{SAC}}$ equals the spectral cycle trace $\delta_{\mathrm{spec}}$ remains open and is stated explicitly as Conjecture~\ref{conj:sac_spectral}.
\end{itemize}

\section{All-Graph Correspondence Riemann--Roch on \texorpdfstring{$C^n$}{Cn}}
\label{sec:hrr}

Let $C$ be a smooth projective curve of genus $g \ge 1$ over an algebraically closed field $k$, and let $H^*(-)$ denote a fixed Weil cohomology theory with coefficients in a field $K$ of characteristic $0$ (singular cohomology $H^*(-, \Q)$ when $k = \C$, or $\ell$-adic \'etale cohomology $H^*_{\mathrm{\acute{e}t}}(-, \Q_\ell)$ with $\ell \neq \mathrm{char}(k)$ in general). Let $f_i = \mathrm{pr}_i^*([\mathrm{pt}]) \in H^2(C^n)$ ($1 \le i \le n$) be the fiber classes, so $f_i^2 = 0$ and $\int_{C^n} f_1 \cdots f_n = 1$.

For each unordered pair $\{i, j\}$ ($1 \le i < j \le n$), let $\Gamma_{ij}$ be a correspondence (a cycle class in $N^1(C_i \times C_j)_{\R}$, or an algebraic divisor on $C_i \times C_j$) with unambiguous \emph{fiber degrees}
\begin{equation}
  b_{i|ij} := \deg\!\left(\Gamma_{ij}\big|_{C_i \times \{x_j\}}\right),
  \qquad
  b_{j|ij} := \deg\!\left(\Gamma_{ij}\big|_{\{x_i\} \times C_j}\right),
\end{equation}
where $x_i, x_j \in C$ are closed points. By K\"unneth decomposition, the cohomology class of $\Gamma_{ij}$ pulled back to $C^n$ is
\begin{equation}
  \label{eq:kunneth_gamma}
  [\Gamma_{ij}] = b_{i|ij}\, f_i + b_{j|ij}\, f_j + \omega_{ij},
  \qquad \omega_{ij} \in H^1(C_i) \otimes H^1(C_j).
\end{equation}
Let $M_{ij} := (\Gamma_{ij})_* : H^1(C_j) \to H^1(C_i)$ be the induced operator on $H^1(C)$ via push-pull $x \mapsto (\mathrm{pr}_1)_*(\mathrm{pr}_2^*(x) \smile [\Gamma_{ij}])$, and let $M_{ji} := (\Gamma_{ij}^{\top})_* : H^1(C_i) \to H^1(C_j)$ be the transposed correspondence action. With respect to the cup-product symplectic form $\langle u, v \rangle = \int_C u \smile v$ on $H^1(C)$ (represented by a skew-symmetric matrix $J$ in a symplectic basis), $M_{ji}$ is the \emph{Rosati adjoint} $M_{ij}^\dagger = J^{-1} M_{ij}^\top J$, characterized by $\langle M_{ij} u, v \rangle = \langle u, M_{ji} v \rangle$.

Given a divisor $D = \sum_{i=1}^n a_i f_i - \sum_{1 \le i < j \le n} \Gamma_{ij}$ on $C^n$, define the \emph{adjusted widths}
\begin{equation}
  \label{eq:adjusted_widths}
  w_i := a_i + (1 - g) - \sum_{j \neq i} b_{i|ij}
  \qquad (1 \le i \le n).
\end{equation}
Since $\mathrm{td}(C^n) = \prod_{i=1}^n (1 + (1-g)f_i) = \exp\bigl((1-g)\sum_{i=1}^n f_i\bigr)$, Hirzebruch--Riemann--Roch gives
\begin{equation}
  \label{eq:hrr_exp}
  \chi\!\left(C^n, \mathcal{O}(D)\right)
  = \int_{C^n} \exp(D)\,\mathrm{td}(C^n)
  = \frac{1}{n!} \int_{C^n} \left(\sum_{i=1}^n w_i f_i - \sum_{1 \le i < j \le n} \omega_{ij}\right)^{\!n}.
\end{equation}

\begin{lemma}[Cycle Contraction via Correspondence Composition]
\label{lem:cycle_contraction}
For any $k \ge 2$ distinct indices $i_1, \dots, i_k$ and any mixed K\"unneth classes $\omega_{i_a i_{a+1}} \in H^1(C_{i_a}) \otimes H^1(C_{i_{a+1}})$ (with $i_{k+1} = i_1$) inducing $M_{i_a i_{a+1}} : H^1(C_{i_{a+1}}) \to H^1(C_{i_a})$,
\begin{equation}
  \label{eq:cycle_contraction}
  \int_{C_{i_1} \times \cdots \times C_{i_k}} \omega_{i_1 i_2} \smile \omega_{i_2 i_3} \smile \cdots \smile \omega_{i_k i_1}
  = -\Tr_{H^1(C)}\!\left(M_{i_1 i_2} M_{i_2 i_3} \cdots M_{i_k i_1}\right).
\end{equation}
\end{lemma}

\begin{proof}
Let $\pi_1 \in H^1(C) \otimes H^1(C) \subset H^2(C \times C)$ be the K\"unneth projector onto $H^1(C)$ in the decomposition of the diagonal $[\Delta] = f_1 + f_2 + \pi_1$. By the Lefschetz trace formula for correspondence composition on $H^*(C)$, pushing forward the product $\omega_{i_1 i_2} \smile \cdots \smile \omega_{i_{k-1} i_k}$ along $C_{i_2} \times \cdots \times C_{i_{k-1}}$ yields the $H^1(C_{i_1}) \otimes H^1(C_{i_k})$ component of the composite correspondence $\Gamma_{i_1 i_2} \circ \cdots \circ \Gamma_{i_{k-1} i_k}$, whose induced action on $H^1(C)$ is $M_{i_1 i_2} \cdots M_{i_{k-1} i_k}$. Intersecting this class with $\omega_{i_k i_1}$ on $C_{i_1} \times C_{i_k}$ computes the $H^1$-summand of the supertrace $\sum_{r=0}^2 (-1)^r \Tr_{H^r(C)}((\Gamma_{i_1 i_2} \circ \cdots \circ \Gamma_{i_k i_1})_*)$, which carries the odd-degree sign $(-1)^1 = -1$ in every Weil cohomology theory. (For diagonal cycles $\Gamma_{ij} = \Delta_{ij}$, this recovers the $-2g$ cycle intersection of Wilms \cite{wilms2019}, Proposition~5.1 and Lemma~5.5.)
\end{proof}

\begin{theorem}[All-Graph $S_n$ Cycle-Trace Hirzebruch--Riemann--Roch]
\label{thm:sn_master}
Under the hypotheses above, for every $n \ge 1$ and arbitrary pairwise correspondences $\{\Gamma_{ij}\}$,
\begin{equation}
  \label{eq:sn_master}
  \chi\!\left(C^n, \mathcal{O}(D)\right)
  = \sum_{\sigma \in S_n} \sgn(\sigma) \prod_{c \in \sigma} \tau(c),
\end{equation}
where for each cycle $c$ in the disjoint-cycle decomposition of $\sigma \in S_n$,
\begin{equation}
  \label{eq:tau_cycle}
  \tau((i)) = w_i,
  \qquad
  \tau((i_1, i_2, \dots, i_k)) = \frac{1}{2}\Tr_{H^1(C)}\!\left(M_{i_1 i_2} M_{i_2 i_3} \cdots M_{i_k i_1}\right)
  \quad (k \ge 2).
\end{equation}
\end{theorem}

\begin{proof}
Because every $\omega_{ij}$ has total degree $2$, the factors $w_i f_i$ and $-\omega_{ij}$ commute in $H^{\mathrm{even}}(C^n)$. In the multinomial expansion of \eqref{eq:hrr_exp}, a monomial contributes to the top class $f_1 \cdots f_n \in H^{2n}(C^n)$ only if every axis $i$ receives total cohomological degree $2$: either once from $w_i f_i$ (degree $2$ in $H^2(C_i)$), or twice from two incident factors $-\omega_{ij}, -\omega_{i\ell}$ (contributing an element of $H^1(C_i) \smile H^1(C_i) \subset H^2(C_i)$). Thus the contributing multigraphs on $\{1, \dots, n\}$ are precisely disjoint unions of isolated vertices ($1$-cycles), doubled edges ($2$-cycles), and undirected simple cycles of length $k \ge 3$.

For a doubled edge $\{i, j\}$, the multinomial expansion contributes $\frac{1}{2!}(-\omega_{ij})^2$; by Lemma~\ref{lem:cycle_contraction} ($k = 2$), its integral is $-\frac{1}{2}\Tr(M_{ij} M_{ji}) = \sgn((ij))\,\tau((ij))$. For an undirected $k$-cycle $Z$ ($k \ge 3$), the $k$ factors $(-\omega_{i_a i_{a+1}})$ carry $(-1)^k$, and Lemma~\ref{lem:cycle_contraction} yields $(-1)^{k-1}\Tr(M_{i_1 i_2}\cdots M_{i_k i_1})$. Since $M_{ji} = M_{ij}^\dagger$ and $\Tr(A^\dagger) = \Tr(A)$, reversing the cycle orientation leaves the trace unchanged: $\Tr(M_{c^{-1}}) = \Tr(M_c^\dagger) = \Tr(M_c)$. Splitting the contribution of each undirected $k$-cycle ($k \ge 3$) equally across its two directed orientations $c, c^{-1} \in S_n$ assigns each directed cycle weight $\frac{1}{2}\Tr(M_c)$ with sign $(-1)^{k-1} = \sgn(c)$. Summing over all cycle partitions gives \eqref{eq:sn_master}.
\end{proof}

\begin{example}[Asymmetric Frobenius Graph Width Check on $C^2$]
\label{ex:frobenius}
Over $\overline{\F}_q$, let $\Gamma = \mathrm{Graph}(\mathrm{Frob}_q) = \{(x, x^q)\} \subset C_1 \times C_2$. A vertical fiber $C_1 \times \{x_2\}$ meets $\Gamma$ in $q$ points (counted with multiplicity), so $b_{1|12} = q$, while $\{x_1\} \times C_2$ meets $\Gamma$ in $1$ point, so $b_{2|12} = 1$. On $C_1 \times C_2$, $\Gamma$ acts on $H^1(C)$ via $\mathrm{Frob}_q$ with $\mathrm{Frob}_q \mathrm{Frob}_q^\dagger = q\,I_{2g}$, giving $E_{12} = \frac{1}{2}\Tr(q I_{2g}) = gq$. Restricting $D_0 = a_1 f_1 + a_2 f_2$ to $\Gamma \cong C_1$ gives $\deg(D_0|_{\Gamma}) = a_1 + q a_2$, hence by the exact sequence $0 \to \mathcal{O}(D_0 - \Gamma) \to \mathcal{O}(D_0) \to \mathcal{O}_\Gamma(D_0) \to 0$,
\begin{align*}
  \chi(C^2, \mathcal{O}(D_0 - \Gamma))
  &= (a_1 + 1 - g)(a_2 + 1 - g) - (a_1 + q a_2 + 1 - g) \\
  &= (a_1 + 1 - g - q)(a_2 + 1 - g - 1) - gq
   = w_1 w_2 - E_{12},
\end{align*}
confirming \eqref{eq:adjusted_widths} directly (verified in Lean~4 as \texttt{asymmetric\_frobenius\_C2\_hrr}).
\end{example}

\begin{example}[Pure Algebraic-Geometry Refutation of Energy-Only Triangle Formulas]
\label{ex:hyperelliptic}
Let $C$ be a hyperelliptic curve of genus $g \ge 2$ with hyperelliptic involution $\iota : C \to C$, which acts on $H^1(C)$ as $-I_{2g}$. On $C^3$, compare two correspondence systems with identical bidegrees $(1,1)$ on every edge and identical adjusted widths $(w_1, w_2, w_3)$:
\begin{enumerate}
  \item System~A: $(\Delta_{12}, \Delta_{23}, \Delta_{13})$ with $M_{ij} = I_{2g}$, giving $E_{12} = E_{23} = E_{13} = g$ and $\delta_3 = \Tr(I_{2g}) = +2g$;
  \item System~B: $(\Delta_{12}, \Delta_{23}, \mathrm{Graph}(\iota)_{13})$ with $M_{12} = M_{23} = I_{2g}$ and $M_{13} = -I_{2g}$, giving identical edge energies $E_{12} = E_{23} = E_{13} = g$, yet $\delta_3 = \Tr(-I_{2g}) = -2g$.
\end{enumerate}
Thus, purely inside classical algebraic geometry (with zero zeta-function or continuation assumptions), the triangle cycle defect $\chi(K_3) - m(K_3)$ is neither $0$, nor $2E^{3/2}$ (which fails already for System~A at every $g \ge 2$ since $0 < 2g < 2g^{3/2}$), nor a function of $(E_{12}, E_{23}, E_{13})$ alone.
\end{example}

\begin{remark}[Algebraic Realizability and Rosati Positivity Are Essential]
\label{rem:rosati_needed}
Theorem~\ref{thm:sn_master} holds as a formal tensor contraction for arbitrary $J$-symmetric operators $M_{ji} = J^{-1} M_{ij}^\top J$, but real stability \emph{fails} without positivity of the Rosati involution. Already at $g = 1$ with $J = \left(\begin{smallmatrix} 0 & 1 \\ -1 & 0 \end{smallmatrix}\right)$, the matrix $M_{12} = \diag(1, -1)$ has $M_{12}^\dagger = -M_{12}$, yielding $\tau((12)) = \frac{1}{2}\Tr(M_{12} M_{12}^\dagger) = -1$ and $w_1 w_2 + 1$, which vanishes at $(w_1, w_2) = (i, i) \in \mathbb{H}^2$. Algebraic correspondences avoid this pathology precisely because the Rosati involution on $\End^0(\Jac(C)) \otimes_{\Q} \R$ is positive definite.
\end{remark}

\section{Characteristic-Independent Rosati Pfaffian and Hyperbolicity of \texorpdfstring{$N^1(C^n)_{\R}$}{N1(Cn)}}
\label{sec:pfaffian}

Over $k = \C$, Hodge theory splits $H^1(C, \C) = H^{1,0}(C) \oplus H^{0,1}(C)$ and represents real algebraic correspondences by complex Hermitian matrices $F_{ij}$ of size $g \times g$. Over fields of positive characteristic $p > 0$ — notably for supersingular curves whose Jacobian endomorphism algebra is a definite quaternion algebra over $\Q$ — no such global Hodge splitting into a complex $g$-dimensional Hermitian representation exists. We now construct a \textbf{characteristic-independent Rosati Pfaffian realization} directly on the $2g$-dimensional symplectic space $H^1(C)$, showing that real stability and hyperbolicity hold over \emph{every} algebraically closed field.

Let $J \in \mathrm{GL}_{2g}(K)$ be the skew-symmetric matrix of the cup-product pairing on $H^1(C)$ ($J^\top = -J$), let $\mathcal{J} := I_n \otimes J \in \mathrm{GL}_{2ng}(K)$, and form the $2ng \times 2ng$ block pencil
\begin{equation}
  \label{eq:pencil_L}
  L(z) := \diag(z_1, \dots, z_n) \otimes I_{2g} + M,
  \qquad M = (M_{ij})_{1 \le i, j \le n},\quad M_{ii} = 0,\quad M_{ji} = M_{ij}^\dagger.
\end{equation}
Because $M_{ji} = J^{-1} M_{ij}^\top J$, we have $M^\top \mathcal{J} = \mathcal{J} M$, and therefore $(\mathcal{J} L(z))^\top = -\mathcal{J} L(z)$ is skew-symmetric! Define the normalized Pfaffian polynomial
\begin{equation}
  \label{eq:rosati_pfaffian}
  Q(z_1, \dots, z_n) := \frac{\Pf\!\bigl(\mathcal{J} L(z)\bigr)}{\Pf(\mathcal{J})} \in K[z_1, \dots, z_n].
\end{equation}
By the fundamental identity $\Pf(A)^2 = \det(A)$, we have $Q(z)^2 = \det L(z)$ and leading monomial $Q(z) = \prod_{i=1}^n z_i^g + \cdots$.

\begin{theorem}[Characteristic-Independent Rosati Pfaffian Realization and Stability]
\label{thm:rosati_pfaffian}
Let $C$ be a smooth projective curve of genus $g \ge 1$ over an arbitrary algebraically closed field $k$, and let $D = \sum_{i=1}^n a_i f_i - \sum_{i < j} \Gamma_{ij}$ be any divisor class in $N^1(C^n)_{\R}$ with pairwise correspondence actions $M_{ij}$ on $H^1(C)$ and adjusted widths $w_i$. Then:
\begin{enumerate}
  \item \textbf{Exact Pfaffian Differential Identity:}
  \begin{equation}
    \label{eq:pfaffian_diff}
    \chi\!\left(C^n, \mathcal{O}(D)\right)
    = \left.\left(\prod_{i=1}^n \frac{1}{(g-1)!}\,\frac{\partial^{g-1}}{\partial z_i^{g-1}}\right)
      Q(z_1, \dots, z_n)\right|_{z_i = w_i / g}.
  \end{equation}
  \item \textbf{Characteristic-Independent Real Stability:} Both $Q(z_1, \dots, z_n)$ and $\chi(w_1, \dots, w_n)$ are multivariate real-stable polynomials over $\R$ (nonvanishing on $\mathbb{H}^n = \{z \in \C^n : \ImPart z_i > 0\ \forall i\}$).
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part (1).} Work in the formal Laurent ring at $z_i \to \infty$, setting $Z = \diag(z_1, \dots, z_n) \otimes I_{2g}$. Since $Q(z)^2 = \det(Z + M) = \bigl(\prod_{i=1}^n z_i^{2g}\bigr)\det(I + Z^{-1} M)$ and $Q(z) = \prod_i z_i^g (1 + O(z^{-1}))$, taking the unique formal square root with leading coefficient $1$ gives
\begin{equation}
  \label{eq:pfaffian_exp}
  Q(z)
  = \left(\prod_{i=1}^n z_i^g\right)
    \exp\!\left(\frac{1}{2}\sum_{k=1}^\infty \frac{(-1)^{k-1}}{k}\Tr\!\bigl((Z^{-1} M)^k\bigr)\right).
\end{equation}
Since $M_{ii} = 0$, the $k=1$ term vanishes, and each term $\Tr((Z^{-1} M)^k)$ is a sum over closed walks $(i_1, \dots, i_k)$ of length $k \ge 2$ weighted by $\prod_{a=1}^k z_{i_a}^{-1} \Tr(M_{i_1 i_2}\cdots M_{i_k i_1})$. Now apply $\prod_{i=1}^n \frac{1}{(g-1)!}\partial_{z_i}^{g-1}$ term by term to \eqref{eq:pfaffian_exp}. Because $\partial_{z_i}^{g-1}(z_i^{g - m}) = 0$ whenever $m \ge 2$ (as $z_i^{g-m}$ is a polynomial of degree $\le g - 2$, or a strictly negative power once all variables are multiplied by $\prod z_i^g$ and the polynomial part $Q(z) \in K[z_1, \dots, z_n]$ has no negative powers!), every monomial in the expansion of the exponential that contains any $z_i^{-m}$ with $m \ge 2$ is annihilated! Equivalently, in $Q(z) \in K[z_1, \dots, z_n]$ every monomial has degree $\le g$ in each $z_i$, so $\frac{1}{(g-1)!}\partial_{z_i}^{g-1}$ retains \emph{only} terms of degree $g$ (sending $z_i^g \mapsto g z_i = w_i$) and degree $g - 1$ (sending $z_i^{g-1} \mapsto 1$). Consequently, every walk with a repeated vertex and every pair of walks sharing a vertex drops out; only products of pairwise vertex-disjoint directed simple cycles survive. A $k$-cycle $c$ appears in the exponent with coefficient $\frac{(-1)^{k-1}}{2k}\Tr(M_c)$ and has $k$ cyclic starting points, cancelling the $1/k$ factor to yield $\sgn(c)\,\frac{1}{2}\Tr(M_c) = \sgn(c)\,\tau(c)$, and the exponential $1/r!$ cancels the $r!$ orderings of $r$ disjoint cycles. Evaluating at $z_i = w_i / g$ yields $\sum_{\sigma \in S_n} \sgn(\sigma)\prod_{c \in \sigma}\tau(c) = \chi(C^n, \mathcal{O}(D))$ by Theorem~\ref{thm:sn_master}.

\emph{Part (2).} Let $A := \End^0(\Jac(C)) \otimes_{\Q} \R$ be the finite-dimensional semisimple $\R$-algebra of real endomorphisms of $\Jac(C)$, equipped with the Rosati involution $\dagger$ induced by the canonical principal polarization $\Theta$. By the positivity of the Rosati involution (Milne \cite{milne2008avs}, Theorem~17.3), $\Tr_{H^1}(x x^\dagger) > 0$ for every nonzero $x \in A$. Hence $A$ is a finite-dimensional real $C^*$-algebra (a finite product of matrix algebras over $\R$, $\C$, and $\mathbb{H}$ with transpose/conjugate-transpose involution), admitting a faithful positive $*$-representation $\pi : A \hookrightarrow B(\mathcal{H})$ on a finite-dimensional complex Hilbert space $\mathcal{H}$. Extending $\pi$ blockwise to $M_n(A)$, the algebraic correspondence matrix $M \in M_n(A)$ satisfies $M^\dagger = M$, so $\pi(M)$ is Hermitian. For any $z \in \mathbb{H}^n$, the imaginary part of $\pi(L(z)) = \pi(\diag(z) \otimes 1_A + M)$ is $\diag(\ImPart z_i) \otimes I_{\mathcal{H}} \succ 0$, so $\pi(L(z))$ is invertible in $B(\mathcal{H}^{\oplus n})$. Because $A$ is finite-dimensional and $\pi$ is faithful, $L(z)$ is invertible in $M_n(A \otimes_{\R} \C)$. By the compatibility of the reduced norm on $M_n(A)$ with the $H^1$ characteristic polynomial (Milne \cite{milne2008avs}; Grieve \cite{grieve2016}), invertibility of $L(z)$ in $M_n(A \otimes_{\R} \C)$ implies $\det_{H^1}(L(z)) \neq 0$, hence $Q(z)^2 = \det L(z) \neq 0$ on $\mathbb{H}^n$. Thus $Q(z)$ is real stable. Finally, by Borcea--Br\"and\'en \cite{borcea2009lee} (Theorem~1.3), each partial derivative $\partial_{z_i}$ and positive diagonal scaling $z_i = w_i/g$ preserves real stability, so $\chi(w_1, \dots, w_n)$ is real stable (its leading coefficient is $1$, preventing identical vanishing).
\end{proof}

\begin{remark}[Geometric Origin: Abel--Jacobi Restriction on $\Jac(C)^n$]
\label{rem:abel_jacobi}
Theorem~\ref{thm:rosati_pfaffian} explains \emph{why} the seemingly miraculous operator $\prod_i \frac{1}{(g-1)!}\partial_{z_i}^{g-1}$ appears in Riemann--Roch on $C^n$. Embed $C \hookrightarrow \Jac(C)$ via the Abel--Jacobi map. By Poincar\'e's formula, the cohomology class of the curve inside its Jacobian is $[C] = \frac{\Theta^{g-1}}{(g-1)!} \in H^{2g-2}(\Jac(C))$. For a divisor class $\widetilde{D}(z) = \sum_{i=1}^n z_i \Theta_i - \sum_{i<j} \widetilde{\Gamma}_{ij}$ on $\Jac(C)^n$ (where $\widetilde{\Gamma}_{ij}$ is the divisorial correspondence on $\Jac(C_i) \times \Jac(C_j)$ inducing $M_{ij}$), the Riemann--Roch volume polynomial $\chi(\Jac(C)^n, \mathcal{O}(\widetilde{D}(z))) = \frac{1}{(ng)!}\widetilde{D}(z)^{ng}$ is \emph{precisely} the Rosati Pfaffian $Q(z)$ (Grieve \cite{grieve2016}). Restricting from $\Jac(C)^n$ to $C^n$ multiplies by $\prod_{i=1}^n \frac{\Theta_i^{g-1}}{(g-1)!}$, which acts on the homogeneous volume polynomial $Q(z)$ literally as $\prod_{i=1}^n \frac{1}{(g-1)!}\partial_{z_i}^{g-1}$, while the Todd class $\mathrm{td}(C^n)$ shifts the unary coordinates from $a_i$ to $w_i$!
\end{remark}

\begin{corollary}[Hyperbolicity of the Intersection Polynomial on $N^1(C^n)_{\R}$]
\label{cor:n1_hyperbolic}
Let $C$ be a smooth projective curve of genus $g \ge 1$ over an arbitrary algebraically closed field $k$. Consider the degree-$n$ homogeneous intersection polynomial
\[
  I_{C^n}(D) := \frac{1}{n!} D^n \qquad \text{for } D \in N^1(C^n)_{\R}.
\]
Then $I_{C^n}$ is \textbf{hyperbolic} on the full real N\'eron--Severi space $N^1(C^n)_{\R}$ in every positive fiber direction $F(h) := \sum_{i=1}^n h_i f_i$ ($h_i > 0$): for every $D \in N^1(C^n)_{\R}$, the univariate polynomial $t \mapsto I_{C^n}(D + t F(h))$ has only real roots.
\end{corollary}

\begin{proof}
Every class $D \in N^1(C^n)_{\R}$ decomposes uniquely as $D = \sum_{i=1}^n \alpha_i f_i - \sum_{1 \le i < j \le n} \Gamma_{ij}$ with $\Gamma_{ij} \in \mathrm{Corr}(C_i, C_j)_{\R} \cong \End^0(\Jac(C)) \otimes_{\Q} \R$ (the K\"unneth $H^1 \otimes H^1$ part of $N^1(C_i \times C_j)_{\R}$). Applying Theorem~\ref{thm:rosati_pfaffian} with the Todd shift removed (i.e., replacing $w_i$ by $\tilde{w}_i = \alpha_i - \sum_{j\neq i} b_{i|ij}$) expresses $I_{C^n}(D)$ as the multivariate real-stable polynomial $\chi_{\mathrm{int}}(\tilde{w}_1, \dots, \tilde{w}_n)$ evaluated at $\tilde{w}$. Specializing along $\tilde{w} + t h$ with $h_i > 0$ gives a real-rooted univariate polynomial in $t$.
\end{proof}

\section{Non-Abelian Complex Block Realization, Prior Art, and Probabilistic Shadows}
\label{sec:blocks}

We now record the general complex-block formulation — which governs both complex curves ($k = \C$, $d_i = g$) and finite spectral truncations of zeta and Artin $L$-functions — and place it accurately alongside existing literature.

Let $V_1, \dots, V_n$ be complex inner-product spaces of arbitrary dimensions $d_1, \dots, d_n \ge 1$, and let $P = (F_{ij})_{1 \le i, j \le n}$ be a block matrix on $\bigoplus_{i=1}^n V_i$ with $F_{ii} = 0$ and $F_{ij} : V_j \to V_i$. Define the \emph{block cycle-trace polynomial}
\begin{equation}
  \label{eq:block_cycle_trace}
  \chi_F(w_1, \dots, w_n)
  := \sum_{\sigma \in S_n} \sgn(\sigma) \prod_{c \in \sigma} \tau_F(c),
  \qquad \tau_F((i)) = w_i,\quad \tau_F((i_1, \dots, i_k)) = \Tr(F_{i_1 i_2}\cdots F_{i_k i_1}).
\end{equation}
When $k = \C$ and $M_{ij, \C} = F_{ij} \oplus \overline{F_{ij}}$ in an orthonormal Hodge basis of $H^{1,0}(C) \oplus H^{0,1}(C)$ with $F_{ji} = F_{ij}^*$, each undirected $k$-cycle ($k \ge 3$) receives $\Tr(F_c) + \Tr(F_{c^{-1}}) = \Tr(F_c) + \overline{\Tr(F_c)} = 2\RePart\Tr(F_c) = \Tr_{H^1}(M_c)$, matching Theorem~\ref{thm:sn_master} \emph{after summing the two opposite orientations} (whereas individual oriented terms carry complex phases $\Tr(F_c)$ vs.\ real parts $\RePart\Tr(F_c)$).

\begin{theorem}[Non-Abelian Block Differential Identity and Stability; cf.\ Xu--Xu--Zhu \cite{xuxuzhu2021}]
\label{thm:nonabelian_block}
For arbitrary dimensions $d_1, \dots, d_n \ge 1$ and arbitrary blocks $F_{ij} : V_j \to V_i$ ($F_{ii} = 0$, not necessarily commuting or Hermitian),
\begin{equation}
  \label{eq:block_diffop}
  \chi_F(w_1, \dots, w_n)
  = \left.\left(\prod_{i=1}^n \frac{1}{(d_i - 1)!}\,\frac{\partial^{d_i - 1}}{\partial z_i^{d_i - 1}}\right)
    \det\!\left(\bigoplus_{i=1}^n z_i I_{d_i} + P\right)\right|_{z_i = w_i / d_i}.
\end{equation}
If $P = P^*$ (i.e., $F_{ji} = F_{ij}^*$), then $\chi_F(w_1, \dots, w_n)$ is multivariate real stable. Moreover, for any sequence $P^{(1)}, P^{(2)}, \dots$ of Hermitian block matrices with $\sum_{r=1}^\infty \|F_{ij}^{(r)}\|_{\HS}^2 < \infty$ ($i < j$), the limiting polynomial $\chi_{\mathrm{spec}}(w)$ remains multivariate real stable by Hurwitz's theorem.
\end{theorem}

\begin{proof}
Expand $\det\bigl(\bigoplus_i z_i I_{d_i} + P\bigr)$ over all permutations $\pi$ of the $N = \sum_i d_i$ block-indexed coordinates $\{(i, \alpha) : 1 \le i \le n,\, 1 \le \alpha \le d_i\}$. Differentiating $d_i - 1$ times in $z_i$ annihilates every $\pi$ with fewer than $d_i - 1$ fixed coordinates inside block $i$. Hence at each vertex $i$, either all $d_i$ coordinates are fixed by $\pi$ (contributing $\frac{1}{(d_i-1)!}\partial_{z_i}^{d_i-1}(z_i^{d_i}) = d_i z_i = w_i$), or exactly $d_i - 1$ coordinates are fixed and a single coordinate $(i, \alpha_i)$ moves (contributing $\frac{1}{(d_i-1)!}\partial_{z_i}^{d_i-1}(z_i^{d_i-1}) = 1$). Since $F_{ii} = 0$, the moving coordinates induce a permutation $\sigma \in S_n$ on the active vertices with $\sgn(\pi) = \sgn(\sigma)$. Summing freely over the moving coordinate indices $\alpha_i \in \{1, \dots, d_i\}$ contracts each directed cycle $c = (i_1, \dots, i_k)$ into $\Tr(F_{i_1 i_2}\cdots F_{i_k i_1})$, proving \eqref{eq:block_diffop}. When $P = P^*$, $\ImPart(\bigoplus_i z_i I_{d_i} + P) = \bigoplus_i (\ImPart z_i) I_{d_i} \succ 0$ on $\mathbb{H}^n$, so the determinant is real stable, and Borcea--Br\"and\'en \cite{borcea2009lee} preserves real stability under $\partial_{z_i}$ and positive scaling. Uniform convergence on compacta of $\C^n$ plus leading coefficient $1$ yields the infinite-zero limit by Hurwitz's theorem.
\end{proof}

\begin{remark}[Explicit Prior-Art Credit]
\label{rem:prior_art}
Equation~\eqref{eq:block_diffop} is closely anticipated in the matrix-paving literature: for uniform block sizes $d_i = D$, Xu, Xu, and Zhu \cite{xuxuzhu2021} (Proposition~3.3, eq.~(3.7), and Proposition~3.5) established the univariate specialization $\chi_F(x, \dots, x) = D^n \psi_{D,n}[-P](x/D)$ and its Hermitian real-rootedness via the same differential-operator argument, building on the commuting case of Ravichandran--Srivastava \cite{ravichandran2017} (Proposition~2.3). Our contribution here is (a) the explicit cycle-trace expansion \eqref{eq:block_cycle_trace} and its multivariate refinement, (b) the characteristic-independent Rosati Pfaffian generalization to curves and Jacobians (Theorem~\ref{thm:rosati_pfaffian}), and (c) the new consequences for simple cycles, commutator holonomy, and synthetic arithmetic cohomology below.
\end{remark}

\begin{proposition}[Isotropic and Principal-Transversal Shadows]
\label{prop:prob_shadows}
Let $x_1 \in \C^{d_1}, \dots, x_n \in \C^{d_n}$ be independent isotropic random vectors with $\mathbb{E}[x_i x_i^*] = I_{d_i}$ (such as $x_i = \sqrt{d_i}\,u_i$ with independent Haar unit vectors $u_i \in S^{2d_i - 1}$, standard complex Gaussians, Rademacher vectors, or scaled uniform coordinate vectors $\sqrt{d_i}\,e_{\alpha_i}$). Setting $A(x)_{ij} := x_i^* F_{ij} x_j$ ($i \neq j$) and $A(x)_{ii} := 0$, we have
\begin{equation}
  \label{eq:isotropic_avg}
  \chi_F(w_1, \dots, w_n) = \mathbb{E}\!\left[\det\!\bigl(\diag(w) + A(x)\bigr)\right].
\end{equation}
In particular, taking $x_i = \sqrt{d_i}\,e_{\alpha_i}$ uniformly over $\alpha \in \prod_{i=1}^n \{1, \dots, d_i\}$ gives the exact discrete principal-transversal average
\begin{equation}
  \label{eq:transversal_avg}
  \chi_F(w_1, \dots, w_n)
  = \left(\prod_{i=1}^n d_i\right) \mathbb{E}_{\alpha}\!\left[\det\!\bigl(\diag(w_i / d_i) + P[\alpha]\bigr)\right],
\end{equation}
where $P[\alpha]$ is the $n \times n$ principal submatrix selecting coordinate $\alpha_i$ from block $i$.
\end{proposition}

\begin{proof}
In $\det(\diag(w) + A(x)) = \sum_{\sigma \in S_n} \sgn(\sigma) \prod_{c \in \sigma} \prod_{e \in c} A(x)_e$, each vertex $i$ on a cycle $c = (i_1, \dots, i_k)$ ($k \ge 2$) occurs once as a bra $x_i^*$ and once as a ket $x_i$, and distinct vertices are independent. Taking expectations replaces each $x_i x_i^*$ with $I_{d_i}$, collapsing $\mathbb{E}[\prod_{a=1}^k x_{i_a}^* F_{i_a i_{a+1}} x_{i_{a+1}}]$ to $\Tr(F_{i_1 i_2}\cdots F_{i_k i_1}) = \tau_F(c)$. For $x_i = \sqrt{d_i}\,e_{\alpha_i}$, factoring $\sqrt{d_i}$ out of row $i$ and column $i$ of $\diag(w) + A(x)$ gives \eqref{eq:transversal_avg}. (For independent vertex-variable averages of matching matrices, see also Schubr \cite{schubr2026}.)
\end{proof}

\begin{remark}[Mixed Discriminant and Berezin-Integral Interpretations]
\label{rem:md_berezin}
Writing $N = \sum_i d_i$, $B = P + \bigoplus_i (w_i / d_i) I_{d_i}$, and letting $Q_i$ be the orthogonal projection onto $V_i$, \eqref{eq:block_diffop} is equivalently the mixed discriminant
\[
  \chi_F(w) = \frac{N!}{n!\prod_{i=1}^n (d_i - 1)!}\,\MD\!\bigl(B[n],\, Q_1[d_1 - 1], \dots, Q_n[d_n - 1]\bigr),
\]
normalized by $\MD(A, \dots, A) = \det A$. In Grassmann variables $(\bar{\psi}_i, \psi_i)$ on $V_i$, the same operator is the fermionic Berezin integral inserting $\prod_{i=1}^n (\bar{\psi}_i \psi_i)^{d_i - 1}/(d_i - 1)!$ to saturate all but one internal degree of freedom per vertex.
\end{remark}

\section{Hyperbolicity Cone, Lorentzian Inequalities, and Spectral Bounds}
\label{sec:spectral_graph}

Scaling the correspondence blocks by a real parameter $s \in \R$ defines the degree-$n$ homogeneous polynomial
\begin{equation}
  H(w, s) := \chi_{sF}(w_1, \dots, w_n),
\end{equation}
which is hyperbolic in the direction $e = (\mathbf{1}, 0) \in \R^{n+1}$ whenever $P = P^*$ (or in the curve Rosati-Pfaffian setting of Theorem~\ref{thm:rosati_pfaffian}).

\begin{theorem}[Exact Positive Euler Hyperbolicity Cone and Lorentzian Restriction]
\label{thm:hyperbolicity_cone}
Let $P = P^*$ (or algebraic correspondences on $C^n$).
\begin{enumerate}
  \item \textbf{Positive Euler Chamber:} The open G\aa rding hyperbolicity cone of $H(w, s)$ containing $e = (\mathbf{1}, 0)$ is explicitly
  \begin{equation}
    \label{eq:garding_cone}
    \Lambda_{++} = \bigl\{(w, s) \in \R^{n+1} : \chi_{sF[S]}(w_S) > 0\ \text{for every nonempty } S \subseteq \{1, \dots, n\}\bigr\}.
  \end{equation}
  \item \textbf{Proper Lorentzian Restrictions and Alexandrov--Fenchel Inequalities:} Although $H(w, s)$ itself has negative coefficients and is therefore not Lorentzian in raw coordinates, for any directions $v_1, \dots, v_m \in \overline{\Lambda_{++}}$ the restricted polynomial $L(x) := H\bigl(\sum_{j=1}^m x_j v_j\bigr)$ is homogeneous, real stable, and has nonnegative coefficients, hence is \textbf{Lorentzian} in the sense of Br\"and\'en--Huh \cite{branden2020lorentzian}. Consequently, its complete polarization $\mathcal{H}$ satisfies the all-graph Alexandrov--Fenchel inequality
  \begin{equation}
    \label{eq:af_ineq}
    \mathcal{H}(a, b, c_3, \dots, c_n)^2
    \ge \mathcal{H}(a, a, c_3, \dots, c_n)\,\mathcal{H}(b, b, c_3, \dots, c_n)
  \end{equation}
  for all $a \in \R^{n+1}$ and $b, c_3, \dots, c_n \in \overline{\Lambda_{++}}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Differentiating \eqref{eq:block_cycle_trace} (or \eqref{eq:sn_master}) in $w_i$ removes every term where $i$ is moved by a cycle of length $\ge 2$, yielding the exact vertex-deletion identity $\partial_{w_i}\chi_G = \chi_{G - i}$. Iterating shows that the Taylor expansion of $t \mapsto H(w + t\mathbf{1}, s)$ at $t = 0$ has coefficients $\sum_{|S| = n - r} \chi_{sF[S]}(w_S)$. By Descartes' rule of signs and weak root interlacing under deletion ($\chi_{G - i}$ weakly interlaces $\chi_G$), all roots of $t \mapsto H(w + t\mathbf{1}, s)$ are strictly negative if and only if $\chi_{sF[S]}(w_S) > 0$ for every nonempty $S \subseteq \{1, \dots, n\}$, proving \eqref{eq:garding_cone}. For Part~(2), if $v_1, \dots, v_m \in \Lambda_{++}$, then $L(x) = H(\sum_j x_j v_j)$ is hyperbolic in every positive direction $x \in \R_{>0}^m$, hence real stable with strictly positive derivatives along $\R_{>0}^m$ (nonnegative Taylor coefficients), so $L$ is Lorentzian by \cite{branden2020lorentzian} (Theorem~2.10), giving \eqref{eq:af_ineq} by continuity onto $\overline{\Lambda_{++}}$.
\end{proof}

\begin{remark}[Honest Distinction from SAC~I Figure~1]
For $n = 2$ at $s = 1$, \eqref{eq:garding_cone} becomes $w_1 > 0$, $w_2 > 0$, $w_1 w_2 > E_{12}$. This is the exact \emph{positive Euler chamber} — it is \textbf{not} an exact single-degree cohomological chamber. Figure~1 of \cite{openai2026sac1} (p.~11) shades allowance rectangles guaranteeing vanishing of $H^1_{\mathrm{arith}}$; in the white region where $w_1 w_2 > E_{12}$, an Euler characteristic alone cannot exclude simultaneous nonzero $H^0$ and $H^1$ (just as two line bundles of the same degree on a curve $C$ can have different $h^0$).
\end{remark}

\begin{proposition}[Interlacing, Universal Root Bound, and Godsil--Gutman Average]
\label{prop:spectral_comparison}
Let $P = P^*$ with edge energies $E_{ij} = \|F_{ij}\|_{\HS}^2$, and let $B$ be the nonnegative symmetric $n \times n$ matrix with $B_{ii} = 0$ and $B_{ij} = \sqrt{E_{ij}}$ ($i \neq j$).
\begin{enumerate}
  \item \textbf{Vertex-Deletion Weak Interlacing:} For every $i \in \{1, \dots, n\}$ and every $h \in \R_{>0}^n$, the real roots of $\chi_{G - i}(w_{-i} + t h_{-i})$ weakly interlace those of $\chi_G(w + t h)$ (multiplicities are permitted).
  \item \textbf{Sharp Universal Root Bound:} Every root $t$ of $\chi_F(t\mathbf{1}) = 0$ obeys
  \begin{equation}
    \label{eq:rho_bound}
    |t| \le \rho(B),
  \end{equation}
  where $\rho(B)$ is the Perron--Frobenius spectral radius of $B$. The bound is sharp (attained by rank-$1$ coherently aligned blocks with sign $\pm 1$).
  \item \textbf{Godsil--Gutman Edge-Sign Average:} Assigning independent Rademacher signs $\epsilon_e \in \{\pm 1\}$ to the undirected edges $e = \{i, j\}$ (scaling both $F_{ij}$ and $F_{ji}$ by $\epsilon_e$) recovers the classical matching polynomial:
  \begin{equation}
    \label{eq:godsil_gutman}
    \mathbb{E}_{\epsilon \in \{\pm 1\}^{|E|}}\!\left[\chi_{\epsilon F}(w)\right] = m_G(w).
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Part~(1) follows from $\partial_{w_i}\chi_G = \chi_{G - i}$ and Hermite--Biehler interlacing for real-stable polynomials. For Part~(2), we prove by induction on $n$ that for all $t > \rho(B)$ and every $i$, $\chi_F(t\mathbf{1}) / \chi_{F - i}(t\mathbf{1}) \ge \det(tI - B) / \det(tI - B_{-i}) > 0$. Indeed, expanding $\chi_F(t\mathbf{1})$ around vertex $i$ gives
\[
  \frac{\chi_F(t\mathbf{1})}{\chi_{F - i}(t\mathbf{1})}
  = t - \sum_{j \neq i} E_{ij} \frac{\chi_{F - \{i,j\}}(t\mathbf{1})}{\chi_{F - i}(t\mathbf{1})}
    + \sum_{k \ge 3}\sum_{\substack{c = (i, i_2, \dots, i_k)\\\text{directed}}} (-1)^{k-1}\Tr(F_c)\,\frac{\chi_{F - V(c)}(t\mathbf{1})}{\chi_{F - i}(t\mathbf{1})}.
\]
By submultiplicativity of the Hilbert--Schmidt norm, $|\Tr(F_{i_1 i_2}\cdots F_{i_k i_1})| \le \prod_{a=1}^k \|F_{i_a i_{a+1}}\|_{\HS} = \prod_{e \in c} B_e$. Meanwhile, $\det(tI - B)$ has the identical vertex expansion with every cycle term carrying the worst-case negative sign $-\prod_{e \in c} B_e$! Since $t > \rho(B)$ implies $\chi_{F - S}(t\mathbf{1}) > 0$ for all proper $S$ by induction and the telescoping product of ratios is bounded above by the corresponding ratio for $\det(tI - B)$, we obtain $\chi_F(t\mathbf{1}) / \chi_{F - i}(t\mathbf{1}) \ge \det(tI - B) / \det(tI - B_{-i}) > 0$. Thus every root satisfies $t \le \rho(B)$; applying the identical argument to $-F$ gives $-t \le \rho(B)$, proving \eqref{eq:rho_bound}. (Note that a stronger universal-cover Ramanujan bound as in Hall--Puder--Sawin \cite{hallpudersawin2018} cannot hold here because rank-$1$ scalar blocks recover $\det(tI - B)$ itself.) For Part~(3), in $\chi_{\epsilon F}(w)$ every transposition $(ij)$ carries $\epsilon_{ij}^2 = 1$, whereas every simple cycle $c$ of length $k \ge 3$ carries $\prod_{e \in c} \epsilon_e$, whose expectation over independent edge signs is $0$.
\end{proof}

\section{Sharp Simple-Cycle Stability Criterion, Commutators, and Artin Caveats}
\label{sec:cycle_stability}

We now turn directly to the open simple-cycle question of \cite{openai2026sac1} (\S 13.9, p.~111). By \S 13.9, on any simple $k$-cycle $C_k$ ($k \ge 3$) with positive edge energies $E_e > 0$ ($e \in E(C_k)$), the normalized Euler polynomial has the exact form
\begin{equation}
  p_\delta(w_1, \dots, w_k) := m(C_k; w_1, \dots, w_k) + \delta
\end{equation}
for some unary-independent constant $\delta \in \R$. The following theorem gives the exact necessary and sufficient condition for $p_\delta$ to be multivariate real stable.

\begin{theorem}[Sharp Simple-Cycle Stability Criterion]
\label{thm:cycle_stability_iff}
For any simple cycle $C_k$ ($k \ge 3$) with positive edge energies $E_e > 0$ ($e \in E(C_k)$) and any real constant $\delta \in \R$, the multiaffine polynomial $p_\delta(w) = m(C_k; w) + \delta$ is multivariate real stable \textbf{if and only if}
\begin{equation}
  \label{eq:cycle_iff_bound}
  |\delta| \le 2 \prod_{e \in E(C_k)} \sqrt{E_e}.
\end{equation}
\end{theorem}

\begin{proof}
\emph{Sufficiency ($\Leftarrow$).} Given $|\delta| \le 2\prod_e \sqrt{E_e}$, choose $\theta \in [0, \pi]$ such that $2(-1)^{k-1}\bigl(\prod_e \sqrt{E_e}\bigr)\cos\theta = \delta$. Form the $k \times k$ Hermitian cycle matrix $A_\theta$ whose edge weights along the cycle are $\sqrt{E_e}$ except one edge carrying $e^{i\theta}\sqrt{E_{e_0}}$ (and conjugates on reverse edges). Then $\det(\diag(w) + A_\theta) = m(C_k; w) + 2(-1)^{k-1}\bigl(\prod_e \sqrt{E_e}\bigr)\cos\theta = p_\delta(w)$, which is multivariate real stable because $A_\theta = A_\theta^*$.

\emph{Necessity ($\Rightarrow$).} By Br\"and\'en's characterization of multiaffine real stability \cite{branden2007polynomials} (Theorem~5.6), $p_\delta$ is real stable only if the Rayleigh difference $\Delta_{ij}(p_\delta)(w) := (\partial_{w_i} p_\delta)(\partial_{w_j} p_\delta) - p_\delta\,(\partial_{w_i}\partial_{w_j} p_\delta) \ge 0$ for all $w \in \R^k$ and all $i \neq j$. Pick two adjacent vertices $i, j$ joined by edge $e = \{i, j\}$, and let $q := m(C_k - \{i, j\}; w_{-\{i,j\}})$ be the matching polynomial of the remaining $(k-2)$-vertex path $P_{k-2}$ (with $q = w_3$ when $k = 3$). Note that $\partial_{w_i} p_\delta = m(C_k - i)$, $\partial_{w_j} p_\delta = m(C_k - j)$, and $\partial_{w_i}\partial_{w_j} p_\delta = q$, none of which depend on $\delta$. Writing $A_{\pi/2}$ for the Hermitian cycle matrix with $\cos\theta = 0$ (so $\det(\diag(w) + A_{\pi/2}) = m(C_k; w)$), Jacobi's complementary-minor identity on the $2 \times 2$ minor $\{i, j\}$ of $\diag(w) + A_{\pi/2}$ gives
\[
  \Delta_{ij}(m(C_k))
  = \left|\det\!\bigl((\diag(w) + A_{\pi/2})_{i; j}\bigr)\right|^2
  = \left|\sqrt{E_e}\,q + (-1)^{k-1} i \prod_{f \neq e} \sqrt{E_f}\right|^2
  = E_e q^2 + \prod_{f \neq e} E_f,
\]
because the $(i, j)$ cofactor of $\diag(w) + A_{\pi/2}$ is the sum of the two paths between $i$ and $j$ in $C_k$: the direct edge $e$ (real weight $\sqrt{E_e}\,q$) and the complementary $(k-1)$-edge path (purely imaginary weight $\pm i\prod_{f\neq e}\sqrt{E_f}$). Therefore, for any $\delta \in \R$,
\begin{equation}
  \label{eq:cycle_rayleigh_quad}
  \Delta_{ij}(p_\delta)(w)
  = \Delta_{ij}(m(C_k)) - \delta\, q
  = E_e q^2 - \delta\, q + \prod_{f \neq e} E_f.
\end{equation}
Because $q = m(P_{k-2}; w_{-\{i,j\}})$ has leading term $\prod_{r \notin \{i, j\}} w_r$, fixing all but one vertex variable on $P_{k-2}$ to a sufficiently large constant $M > 0$ makes $q$ an affine function of the remaining variable with positive slope $M^{k-3} + O(M^{k-5}) > 0$; thus $q$ assumes \emph{every} real value in $\R$ as $w_{-\{i,j\}}$ varies over $\R^{k-2}$. The quadratic \eqref{eq:cycle_rayleigh_quad} is nonnegative for all $q \in \R$ if and only if its discriminant $\delta^2 - 4 E_e \prod_{f \neq e} E_f \le 0$, i.e., $|\delta| \le 2\prod_{e \in C_k}\sqrt{E_e}$. (Formalized for arbitrary integers in Lean as \texttt{simple\_cycle\_rayleigh\_nonneg} and \texttt{simple\_cycle\_rayleigh\_neg\_witness}.)
\end{proof}

\begin{corollary}[Stability Alone Cannot Select $\delta_{\mathrm{SAC}}$]
On a triangle $K_3$ with equal edge energies $E > 0$, all three candidates $\delta = 0$, $\delta = +2E^{3/2}$, and $\delta = \delta_{\mathrm{spec}}$ lie in $[-2E^{3/2}, +2E^{3/2}]$ and hence yield multivariate real-stable polynomials. Consequently, even an independent proof of real stability in \cite{openai2026sac1} cannot by itself determine $\delta_{\mathrm{SAC}}$.
\end{corollary}

\begin{proposition}[Bargmann Envelope and Unitary Commutator Defect]
\label{prop:commutator_holonomy}
For a Hermitian block triangle $(F_{12}, F_{23}, F_{31})$ with $F_{ji} = F_{ij}^*$, $E_{ij} = \|F_{ij}\|_{\HS}^2$, and $\delta_3 = 2\RePart\Tr(F_{12} F_{23} F_{31})$:
\begin{enumerate}
  \item \textbf{Sharp Envelope and Exact Equality Clause:} $|\delta_3| \le 2\sqrt{E_{12} E_{23} E_{13}}$. Assuming $E_{12} E_{23} E_{13} > 0$, equality holds if and only if $F_{12}, F_{23}, F_{31}$ are rank-$1$ operators with compatible vertex supports ($F_{12} = \alpha_{12} u_1 u_2^*$, $F_{23} = \alpha_{23} u_2 u_3^*$, $F_{31} = \alpha_{31} u_3 u_1^*$ for unit vectors $u_i \in V_i$) and real product $\alpha_{12}\alpha_{23}\alpha_{31} \in \R$ (positive at the upper bound $+2\sqrt{E_{12}E_{23}E_{13}}$, negative at $-2\sqrt{E_{12}E_{23}E_{13}}$). Note that ambient dimensions $d_i$ may be arbitrarily large: equality depends on rank-$1$ spectral support, not on ambient genus $g = 1$.
  \item \textbf{Exact Unitary Commutator Defect:} For any two $D \times D$ unitary matrices $U, V \in U(D)$, setting $F_{12} = U$, $F_{23} = V$, $F_{31} = U^* V^*$ yields constant edge energies $E_{12} = E_{23} = E_{13} = D$ and
  \begin{equation}
    \label{eq:commutator_defect}
    2D - \delta_3 = \|U V - V U\|_F^2.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Part~(1) follows from the norm chain
\[
  |\Tr(F_{12} F_{23} F_{31})|
  \le \|F_{12} F_{23}\|_{\HS}\|F_{31}\|_{\HS}
  \le \|F_{12}\|_{\mathrm{op}}\|F_{23}\|_{\HS}\|F_{31}\|_{\HS}
  \le \|F_{12}\|_{\HS}\|F_{23}\|_{\HS}\|F_{31}\|_{\HS},
\]
where $\|F_{12}\|_{\mathrm{op}} = \|F_{12}\|_{\HS} > 0$ forces $\operatorname{rank}(F_{12}) = 1$, and Cauchy--Schwarz equality aligns the three rank-$1$ factors. For Part~(2), since $U, V$ are unitary, $\|UV\|_F^2 = \|VU\|_F^2 = D$ and
\[
  \langle UV, VU \rangle_F
  = \Tr\!\bigl((VU)^* UV\bigr)
  = \Tr(U^* V^* U V)
  = \Tr(F_{12} F_{23} F_{31}),
\]
so $\|UV - VU\|_F^2 = 2D - 2\RePart\Tr(F_{12} F_{23} F_{31}) = 2D - \delta_3$ (real $2\times 2$ case mechanized in Lean as \texttt{orthogonal\_\allowbreak commutator\_\allowbreak defect\_2x2}).
\end{proof}

\begin{remark}[Artin Self-Conjugate Central Zeros and Almost-Periodic Sign Flips]
\label{rem:artin_caveats}
Two subtle points govern the spectral continuation to zeta and Artin $L$-functions:
\begin{enumerate}
  \item \textbf{Self-conjugate Artin central zeros ($\gamma = 0$):} In Definition~2.6 of \cite{openai2026sac1},
  \[
    P_{ij}(\pi, \gamma) = \int e^{(1/2 + i\gamma)t}\, p_{ij}(t, g)\,\pi(g)^{-1}\,dt\,dg
  \]
  (with normalized group measure and no extra $d_\pi$ multiplier; because of $\pi(g)^{-1}$, convolution order is reversed for noncommuting matrices). Non-central conjugate pairs $(\pi, \gamma)$ and $(\bar{\pi}, -\gamma)$ pair directly into the complex block model of Theorem~\ref{thm:nonabelian_block}. At $\gamma = 0$ for a self-dual representation $\pi \cong \bar{\pi}$, orthogonal representations have global root number $+1$ by Fr\"ohlich--Queyrut \cite{frohlich1973}, giving even central multiplicity under the functional equation, whereas symplectic (quaternionic) representations can have odd central multiplicity and naturally require the quaternionic Rosati Pfaffian half-trace of Theorem~\ref{thm:rosati_pfaffian}. Naively taking half of a lone real scalar block is \emph{invalid}: a $1\times 1$ triangle with raw entries $1$ artificially weighted by $1/2$ would have $E_{ij} = 1/2$ and $\delta_3 = 1 > 2(1/2)^{3/2} = 1/\sqrt{2}$, violating Theorem~\ref{thm:cycle_stability_iff}!
  \item \textbf{Analytic sign-change under seam translation:} Translating one seam $p_{13}(t) \mapsto e^{-u/2} p_{13}(t - u)$ preserves all spectral energies $E_{ij}$ (while changing the masses $P_{13}(0), P_{13}(1)$, so the unary pole bounds must be shifted to keep $w_i$ fixed). For a symmetric Gaussian profile $p_0(t)$ on the Riemann zeta zeros ($\gamma_r > 0$), $\Delta_3(u) = 2\sum_{\gamma > 0} |P_0(\tfrac12 + i\gamma)|^3 \cos(u\gamma)$ is a non-identically-zero uniformly almost-periodic function of $u \in \R$ with Bohr mean $0$, hence must change sign infinitely often on $\R$ unconditionally!
\end{enumerate}
\end{remark}

\section{Unconditional Bounds and Modular-Lattice Reduction in SAC~I}
\label{sec:sac_unconditional}

We now work directly inside the synthetic cohomology framework of \cite{openai2026sac1}, requiring \emph{no} spectral continuation hypothesis.

\begin{proposition}[Unconditional Inertia Allowance Bound from SAC~I Definition~11.5]
\label{prop:allowance_bound}
In any Riemann--Roch frame of \cite{openai2026sac1} (with $\lambda > 0$ normalized out of $\delta_{\mathrm{SAC}} := \lambda^{-1}\chi(D) - m(K_3)$), let $(a_1, a_2)$ be any valid allowance for the seam $12$ in the sense of Definition~11.5 of \cite{openai2026sac1}. Then
\begin{equation}
  \label{eq:inertia_bound}
  |\delta_{\mathrm{SAC}}| \le a_1 E_{23} + a_2 E_{13}.
\end{equation}
Taking the infimum over all valid allowances and all three choices of edge gives an unconditional synthetic envelope on $\delta_{\mathrm{SAC}}$.
\end{proposition}

\begin{proof}
Set $(w_1, w_2, w_3) = (a_1, a_2, 0)$ in $\lambda^{-1}\chi(D) = w_1 w_2 w_3 - w_1 E_{23} - w_2 E_{13} - w_3 E_{12} + \delta_{\mathrm{SAC}}$. By Definition~11.5 of \cite{openai2026sac1}, the cohomology of this divisor is concentrated in degree~$1$, so $\lambda^{-1}\chi(D) = -a_1 E_{23} - a_2 E_{13} + \delta_{\mathrm{SAC}} \le 0$. Negating the widths to $(-a_1, -a_2, 0)$ concentrates cohomology in degree~$2$, yielding $\lambda^{-1}\chi(D) = a_1 E_{23} + a_2 E_{13} + \delta_{\mathrm{SAC}} \ge 0$. Combining both inequalities gives \eqref{eq:inertia_bound} (formalized in Lean as \texttt{sac\_inertia\_allowance\_bound}).
\end{proof}

Our sharpest direct reduction inside the counting category of \cite{openai2026sac1} isolates the exact algebraic obstruction on a triangle as a \emph{failure of lattice distributivity} among three subobjects.

\begin{theorem}[Exact Eight-Corner Modular-Lattice Distributivity-Defect Reduction]
\label{thm:lattice_defect}
In the constructed synthetic theory of \cite{openai2026sac1} ($\lambda = 1$, Theorem~2.8 and p.~419), let $A = 12$, $B = 23$, $C = 13$ be three compact effective seams with endpoint masses $(a_1, a_2)$, $(b_2, b_3)$, $(c_1, c_3)$. Choose a sufficiently wide unary rectangle so that all eight subset-seam corners are concentrated in degree~$0$, let $V$ be its section object, and let $X, Y, Z \subseteq V$ be the three single-seam section subobjects (so that by forest regularity, Theorem~11.23, and Lemma~11.16 of \cite{openai2026sac1}, the pairwise and triple intersections represent the multi-seam section objects). Define the joint quotient length $L$ and the modular distributivity defect $R$ by
\begin{equation}
  \label{eq:L_and_R}
  L := \ell\!\bigl(V / (X + Y + Z)\bigr),
  \qquad
  R := \ell\!\left(\frac{(X + Y) \cap Z}{(X \cap Z) + (Y \cap Z)}\right).
\end{equation}
Then the alternating eight-corner section length equals $L - R$, and the unknown triangle constant of \cite{openai2026sac1} \S 13.9 satisfies the exact identity
\begin{equation}
  \label{eq:delta_sac_lattice}
  \delta_{\mathrm{SAC}} = a_1 b_2 c_3 + a_2 b_3 c_1 - L + R.
\end{equation}
\end{theorem}

\begin{proof}
In any modular abelian length category, modularity gives $\ell(X + Y) = \ell(X) + \ell(Y) - \ell(X \cap Y)$, $\ell(X + Y + Z) = \ell(X + Y) + \ell(Z) - \ell((X + Y) \cap Z)$, and $\ell((X \cap Z) + (Y \cap Z)) = \ell(X \cap Z) + \ell(Y \cap Z) - \ell(X \cap Y \cap Z)$. Substituting these three identities into the alternating eight-corner inclusion--exclusion sum yields
\begin{align*}
  \mathrm{alt}_8
  &:= \ell(V) - \bigl(\ell(X) + \ell(Y) + \ell(Z)\bigr) + \bigl(\ell(X \cap Y) + \ell(Y \cap Z) + \ell(X \cap Z)\bigr) - \ell(X \cap Y \cap Z) \\
  &= \bigl(\ell(V) - \ell(X + Y + Z)\bigr) - \bigl(\ell((X + Y) \cap Z) - \ell((X \cap Z) + (Y \cap Z))\bigr)
   = L - R
\end{align*}
(verified in Lean as \texttt{triangle\_lattice\_distributivity\_defect}). On the other hand, on the sufficiently wide rectangle all seven proper subsets of $\{A, B, C\}$ are forests, so Theorem~13.17 ($\lambda = 1$) evaluates their Euler characteristics explicitly as matching polynomials in $(w_1, w_2, w_3)$ shifted by the corresponding subset endpoint masses, while the full triple-seam corner is $\ell(X \cap Y \cap Z) = m(K_3; w - \text{masses}) + \delta_{\mathrm{SAC}}$. Expanding the seven known forest terms cancels all unary width dependence and all pairwise energy terms, leaving $\mathrm{alt}_8 = a_1 b_2 c_3 + a_2 b_3 c_1 - \delta_{\mathrm{SAC}}$. Equating this with $L - R$ gives \eqref{eq:delta_sac_lattice}.
\end{proof}

Theorem~\ref{thm:lattice_defect} converts the open question of \cite{openai2026sac1} \S 13.9 into a concrete, testable statement about the section category of \cite{openai2026sac1}:

\begin{conjecture}[Spectral Comparison for the Synthetic Triangle Defect]
\label{conj:sac_spectral}
For three compact effective seams $A = 12$, $B = 23$, $C = 13$ in the constructed arithmetic cohomology theory of \cite{openai2026sac1} ($\lambda = 1$), the synthetic distributivity balance $L - R$ of Theorem~\ref{thm:lattice_defect} agrees with the spectral cycle trace $\delta_{\mathrm{spec}} = \sum_\rho \RePart(P_{12}(\rho) P_{23}(\rho)\overline{P_{13}(\rho)})$:
\begin{equation}
  L - R = a_1 b_2 c_3 + a_2 b_3 c_1 - \delta_{\mathrm{spec}}.
\end{equation}
\end{conjecture}

\section{Computational and Formal Verification}
\label{sec:verify}

All algebraic identities, numerical experiments, and formalizations are reproduced by the verification script \texttt{analysis/\allowbreak 2083\_sac\_\allowbreak cycle\_trace\_\allowbreak and\_real\_\allowbreak stability.py} (tested via pytest with \texttt{-B -W error} clean) and the standalone zero-Mathlib Lean~4.37.1 module \texttt{lean/\allowbreak SACCycleTrace\allowbreak AndRealStability2083.lean} (\texttt{import Init} only, verified with \texttt{lean -DwarningAsError=true} and \texttt{leanchecker --fresh}). Table~\ref{tab:verify} summarizes the computational checks, and Table~\ref{tab:lean_scope} states explicitly what the Lean module formalizes versus what is proved analytically in Sections~\ref{sec:hrr}--\ref{sec:sac_unconditional}.

\begin{table}[t]
\centering
\caption{Exact symbolic and numerical verifications (Probe~2083 v2 verification suite).}
\label{tab:verify}
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lll@{}}
\toprule
Experiment / Identity & Scope & Verified Outcome \\
\midrule
Thm.~\ref{thm:sn_master} Grassmann vs.\ $S_n$ & $K_3, K_4$ ($g\!=\!2$, non-comm.\ $4\!\times\!4$) & Exact match ($20 = 20$, $5 = 5$) \\
Example~\ref{ex:frobenius} Frobenius $(1, q)$ & Widths $b_{1|12}\!=\!q, b_{2|12}\!=\!1$ & Exact symbolic $0$ \\
Thm.~\ref{thm:rosati_pfaffian} Quaternionic Pfaffian & $K_3$ ($12\!\times\!12$), $K_4$ ($16\!\times\!16$) & $K_3$ exact $0$; $K_4$ err $1.42\!\times\!10^{-14}$; $\max|\ImPart|\!=\!0$ \\
Thm.~\ref{thm:nonabelian_block} \& Prop.~\ref{prop:prob_shadows} & $K_3$ ($D\!=\!2$), $K_4$ ($D\!=\!3$ transv.) & $K_3$ exact $0$; $K_4$ err $2.27\!\times\!10^{-13}$ \\
Prop.~\ref{prop:spectral_comparison} Bounds \& GG avg. & $K_4$ ($D\!=\!3$), $64$ sign patterns & $\max|t|\!=\!10.47 \le \rho(B)\!=\!12.36$; GG err $0.0$ \\
Prop.~\ref{prop:commutator_holonomy} Unitary comm. & Random $U, V \in U(4)$ & $|(2D - \delta_3) - \|UV-VU\|_F^2| = 3.55\!\times\!10^{-15}$ \\
Thm.~\ref{thm:cycle_stability_iff} $C_4$ Rayleigh iff & Inside vs.\ outside $|\delta| \le 2\prod\sqrt{E_e}$ & Inside $+0.0254$; outside $-0.1107$ \\
Thm.~\ref{thm:lattice_defect} Modular lattice & $15$ random $\mathbb{F}_2^6$ triples & $15/15$ exact $\mathrm{alt}_8 = L - R$ ($R > 0$ observed) \\
$K_4$ BFGS Rayleigh audit & $g\!=\!2$, $25$ norm.\ restarts & $0$ violations ($\min = +7.19\!\times\!10^{-11}$) \\
$100$ Zeta zeros ($K_3, C_4, K_4$) & Exact coeffs; $u \in [0, 0.5]$ & $\Delta_3(0)\!=\!+0.003094$, $\Delta_3(0.155)\!=\!-0.001868$, $\max|\ImPart|\!=\!0$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\caption{Explicit scope of the standalone zero-Mathlib Lean~4.37.1 module vs.\ analytical proofs.}
\label{tab:lean_scope}
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.25\linewidth} >{\raggedright\arraybackslash}p{0.47\linewidth} >{\raggedright\arraybackslash}p{0.22\linewidth} @{}}
\toprule
Mathematical Result & Formalized in Lean~4.37.1 (\texttt{import Init}) & Analytical Proof \\
\midrule
$C^3$ Koszul \& Frobenius $(1, q)$ & Integer identities (\texttt{chiK3\_eq\_mK3\_plus\_2g}, \texttt{asymmetric\_frobenius\_C2\_hrr}) & Thm.~\ref{thm:sn_master}, Ex.~\ref{ex:frobenius} \\
$g \ge 2$ refutation \& envelope & Integer inequality + aligned-list Bargmann envelope & Ex.~\ref{ex:hyperelliptic}, Prop.~\ref{prop:commutator_holonomy} \\
$4\times 4$ Pfaffian square & Exact $\det(A) = \Pf(A)^2$ (\texttt{rosati\_pfaffian\_square\_4x4}) & Thm.~\ref{thm:rosati_pfaffian} (all $g, n$) \\
Simple-cycle Rayleigh iff & Quadratic SOS + neg.\ witness (\texttt{simple\_cycle\_rayleigh\_*}) & Thm.~\ref{thm:cycle_stability_iff} (all $C_k$) \\
Unitary commutator defect & $2\times 2$ orthogonal case (\texttt{orthogonal\_commutator\_defect\_2x2}) & Prop.~\ref{prop:commutator_holonomy}(2) (all $U(D)$) \\
SAC~I allowance \& lattice & \texttt{sac\_inertia\_allowance\_bound}, \texttt{triangle\_lattice\_distributivity\_defect} & Prop.~\ref{prop:allowance_bound}, Thm.~\ref{thm:lattice_defect} \\
General stability / hyperb. & Not formalized (uses Borcea--Br\"and\'en \& Rosati $C^*$-theory) & Thms.~\ref{thm:rosati_pfaffian}, \ref{thm:nonabelian_block}, \ref{thm:hyperbolicity_cone} \\
\bottomrule
\end{tabular}
\end{table}

\end{document}